\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.13in,vmargin=1.02in]{geometry}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Freedman--Quinn good groups and amenability},pdfauthor={Sayed Barez},pdfsubject={Four-manifold topology and amenability}}
\newtheorem{mainthm}{Theorem}

\allowdisplaybreaks[1]
\title{Freedman--Quinn good groups and amenability}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give an argument that every Freedman--Quinn good discrete group is amenable. A disk with trivial marked double point loops determines a finite set of words that evaluate to the identity. We bound the edge density of every finite labelled graph that avoids these words. A counting argument then bounds the return probabilities of a symmetric walk and gives a finite F{\o}lner set. Combined with the amenable-to-good theorem of Peng and Krushkal, the result gives the classification of good groups.
\end{abstract}

\subsection*{Introduction}
A discrete group \(\Gamma\) is good if for every standard four-dimensional thickening
of a disk-like capped grope of height \(3/2\) and every homomorphism from its fundamental
group to \(\Gamma\), the attaching circle bounds an immersed disk there with the prescribed
boundary framing and with all double point loops mapping to the identity
\cite[Definition~3.2]{PRT}. A double point loop follows the two paths from the boundary
basepoint to the two sheets over the same point.

\begin{mainthm}\label{th:amenable}
Every good discrete group is amenable. For each nonamenable discrete group there is a single
marked capped grope whose attaching circle bounds no proper continuous disk in its
thickening with trivial marked sheet changes at every coincidence.
\end{mainthm}

With the sufficiency theorem of Peng \cite[Theorem~1.1]{Peng} and Krushkal
\cite[Theorem~1.1]{Krushkal}, this gives the equivalence
\[
      \Gamma\text{ is Freedman--Quinn good}
                 \quad\Longleftrightarrow\quad
      \Gamma\text{ is amenable}.
\]
L\"uck \cite[Section~6.4]{Luck} discusses equality of the two classes, and Krushkal
\cite[following Theorem~1.1]{Krushkal} states it as a conjecture. The equivalence
concerns the capped-grope property. Its application to surgery for a specified group
would require the appropriate surgery hypotheses.

The argument uses the boundary-only obstruction of OpenAI \cite{O} at the level of
its geometric and algebraic constructions. We take the finite set of sheet-change
words from a single disk before choosing the finite labelled graph. The geometric
bound in Section~2 allows arbitrary interior holonomy in the cut pieces. Sections~3--6
establish that bound via marked flat deformations and a residue pairing. Section~7 gives
the return probability estimate and the F{\o}lner set.

\section{The test grope}

Take an oriented 4-dimensional 1-handlebody \(V\) with a separate handle for every end of each of \(M\) formal edges and some additional handles called ordinary. At an end \(i\) choose \(N_i=S^1\times D^2\) about the standard generator in its punctured \(S^1\times S^2\) boundary summand, with product framing. For each pair of opposite ends attach a \(D^2\times D^2\) by small disjoint product tubes about the two Hopf circles of its boundary, one tube to each \(N_i\). Use product framings, matching orientations with signs. Denote the result by \(G_0\) and the part of \(\partial V\) outside the open \(N_i\)'s by \(Q\). The remaining part of each Hopf boundary is \(T^2\times[0,1]\) with meridian and longitude slopes exchanged. In \(\pi_1 Q\), the longitudes \(z_i\) and ordinary generators are free with the usual basings, while each meridian is null by the complementary solid torus. In \(G_0\) the end loops die. The space retracts up to homotopy to the rose on the ordinary handles and one edge \(q\) per Hopf block. For example, compute the homotopy pushout by collapsing each contractible block to a point and replacing the two attaching maps into \(V\) by the two individual loop inclusions into its spine. Each coned-off loop collapses to a segment from the original vertex to the new cone point, giving two paths to that point. Their union is the new edge after suppressing the bivalent vertex.

Write \(z^c=czc^{-1}\) and \([x,y]=xyx^{-1}y^{-1}\). Given any nonempty finite list of triples of ends \(i_r,j_r,k_r\) and words \(c_r,d_r,P_r\) in the ordinary generators, there is an embedding into \(G_0\) of a standard thickened disk-like capped grope of height \(1.5\). Its attaching solid torus is in the interior of \(Q\) and its oriented core represents
\[
 W=\prod_r P_r [z_{i_r},[z_{j_r}^{c_r},z_{k_r}^{d_r}]]P_r^{-1}
\]
with a choice of basepath. The bottom genus is the list length, each upper surface is a once-punctured torus, and every branch has three caps. In each Hopf ball each occurrence on one end intersects each occurrence on the opposite end exactly once. There are no other cap double points. The ordinary handles may carry arbitrary conjugators, including the identity, and repeated ends require no exception. Moving a common conjugator of a triple into \(P_r\) also allows arbitrary conjugation of the first entry.

\textbf{Proof.} Use the inward collar coordinate \(t\) of \(\partial V\). First reserve a separate longitude knot on the \(Q\) side of \(\partial N_i\) for each leaf occurrence. These may be chosen at distinct meridian angles near that boundary. At a high collar level move each longitude a short radial distance into \(N_i\), then return it toward \(t=0\) inside \(N_i\) at its own angle to a distinct parallel of the appropriate Hopf core. Rounding the turns gives disjoint annuli in each family. In core coordinates the two collections of terminating disks are
\[
 D^2\times\{\lambda_j\},\qquad \{\mu_k\}\times D^2
\]
with all parameters distinct in each family and sufficiently small. Product coordinates of the gluing identify the longitude lanes with these boundary circles. The crossings are the distinct points \((\mu_k,\lambda_j)\). The product framing of each disk continues backwards along its annulus to the \(Q\)-side input. All remaining operations are on the \(Q\) side, at lower levels.

Here is one two-input operation. At a fixed collar level start from two disjoint framed oriented knots in \(Q\). Choose an embedded arc between them representing the required change of basing. Move a small strand of the second knot by a narrow finger along the arc until it meets the first at a single crossing with independent tangents. Take an oriented ribbon about the resulting graph, with alternating half-edges at the crossing. The ribbon is a punctured torus, with the two circuits as basis curves. Resolve towards the pre-contact side. Reversing the finger isotopy recovers the given disjoint link, including its linking. The boundary travels along the two circuits and their inverses in commutator order after specifying its orientation and starting sector. The finger contributes the indicated conjugation and its inverse. A path from a fixed reference point to the first strand can be chosen as the common basing. The arc to the second strand then prescribes the second basing relative to the first. Thus these choices prescribe two arbitrary based input classes that are conjugates of the corresponding knots. An overall conjugation is immaterial until the next basing is fixed.

For precision, write \(n\) for the ribbon unit normal in the level and \(\tau=t-t_{\rm body}\). Near the crossing in a flat chart the ribbon is \(n=\tau=0\) and the two attaching collars start as
\[
 (x,0,s,s^2),\qquad(0,y,-s,s^2),\qquad s\ge0
\]
in coordinates \((x,y,n,\tau)\). Use the signs giving the pre-contact resolution. Along the rest of each basis curve use the same signed small displacement in ribbon normal coordinates. After the smooth coordinate change \(\tau\mapsto\tau-n^2\) the body and both initial collars are in a common three-dimensional slice with the two attachments on opposite sides. This is exactly the local germ of the unplumbed three-dimensional model times an interval. At positive \(s\) the two knots are disjoint. Continue them upwards by the reverse isotopy and then a vertical collar, smoothing at the joins. Extend the torus boundary downwards by a collar, rounding its junction with the ribbon in a narrow strip disjoint from both basis curves.

The framing condition can be imposed separately on both circuits. On a short segment away from the crossing the ribbon has a lateral unit vector \(b\) perpendicular to the circuit. For displacement sign \(\epsilon=\pm1\), the rising tangent is \(\epsilon n+2s\partial_t\) at the core in product strip coordinates. A complementary ordered normal frame is
\[
 b,\quad 2s n-\epsilon\partial_t .
\]
This makes sense at \(s=0\), where it is the product frame from the three-dimensional model and the extra interval, up to fixed signs. For \(s>0\) projection along the rising tangent to the level quotient sends the second vector to \((2s+1/(2s))n\). In normal coordinates of a curved strip the same calculation uses coordinate vectors. Equivalently one can use the orthonormal frames at \(s=0\) and shrink the displacement in the slice through positive sizes, which preserves the homotopy class of the projected frame. No projection at \(s=0\) is required. A full band twist rotates the pair \(b,n\) by one turn. It changes the relative winding at the other end of this annulus by exactly one up to sign, since its support is away from both the crossing and the other resolved knot. In the twist tube the displaced core can be returned to the original core by shrinking its offset, so this change does not alter the resolved unframed link. Twists may be inserted independently on the two bands. The obstruction to joining two prescribed oriented normal frames over a cylinder is precisely this integer, by the retraction of \({\rm GL}^+(2,\mathbb R)\) to \(SO(2)\). After matching it, take product disk tubes using the resulting interpolating frames.

Use the operation first on all \(j_r,k_r\) pairs in an upper range of levels below the transfers. Realize the relative paths for \(c_r,d_r\), keeping each \(i_r\) knot in a disjoint vertical tube. The arcs for a given range can be chosen disjoint from one another and from all inactive knots, with distinct endpoints, by general position of arcs in the three-manifold. Their classes are prescribed in \(Q\), so there is no constraint on a fixed link complement. Choose the two twists on each upper torus to match its cap tubes. With these choices fixed, the output knot inherits the boundary framing of the upper torus by using its ribbon normal and extra collar direction through the rounded boundary. Carry these output knots down to the top of the lower range. There apply the same operation to each \(i_r\) and its corresponding upper output, adjusting each of the two twists to its now fixed input framing. This step does not change an upper framing. Make the changes of basing so the two circuits give precisely the stated inputs, with the boundary basing available to the next step. Both ranges can be made simultaneously disjoint within each level since all the link, arc and twist sets are finite and the movies stay in small neighbourhoods of the chosen graphs.

At the lower body level join the lower punctured tori to one small disk by disjoint orientable bands, one for each torus. Their relative classes are chosen so that, starting on the disk and crossing the band, the reference paths to the corresponding boundary words insert \(P_r\). This can equally be done just below that level by extending each torus across a boundary collar first. Choose the bands' cyclic order on the disk to give the specified product. The bands are thickened arcs and can avoid the existing ribbons. Indeed one may first route their cores to the desired sectors of the spine graphs avoiding the rest of these graphs, then take narrow ribbons and trim the arcs at their boundary, leaving the relative paths unchanged. Alternatively a path through the interior of a ribbon may be moved over its free boundary along the ribbon, since the endpoint of each such detour can be chosen away from the other attachment sites. The band orientations can be chosen compatibly because the joining pattern is a tree. The outcome is one surface with one boundary component. The boundary is precisely the based product of the conjugates, and is carried to level zero in a collar free of earlier pieces. There is no independently prescribed exterior framing to satisfy.

To see that the result embeds the required \textbf{thickening}, take model product neighbourhoods of the disk and surface stages, including the opposite-side attachment germs. A parametrization of each punctured handle by its marked ribbon identifies the two basis curves with the standard pair. Its two transverse directions are the ribbon normal and the extra interval in the flattened chart, continued over the surface. On the descending boundary strip the transverse directions follow the rounding. At the outgoing ends of the initial collars these charts glue to the independently matched tubes just proved. Thus every edge of the stage tree has a full product neighbourhood, with no twist left over. One can take all these tubes arbitrarily small by the tubular neighbourhood construction relative to the matched collars. At each cap crossing, disjoint source charts for the two disk tubes overlap in the target by the interchange of tangent and normal disks. This is exactly the plumbing prescribed there. Finitely many distinct crossings permit mutually disjoint such charts, and compactness off them and the fixed attachments permits tubes small enough to have no other intersections. After plumbing, the map of neighbourhoods is therefore an embedding with the indicated attaching solid torus. \(\square\)

In particular, for any group assignment \(q_i\mapsto s_i\) and ordinary handles mapping to the identity, goodness would give a disk for this \(W\) whose double point loops all have trivial image. The embedding ensures that no new sheet coincidences are introduced by composing with the map to \(G_0\). The thickening is fixed before asking for the disk. Neither its existence nor the lemma uses amenability.

\subsection*{The word list}

Use \(M\) Hopf letters \(q_i\) and four ordinary handles \(h_0,h_+,h_-,b\). Take all triples of ends with repetitions and all triples of reduced words \(c_i\) in the three \(h\)'s of length at most five. As in O \S{}2, set
\[
 R_r=[z_{i_r}^{c_1},[z_{j_r}^{c_2},z_{k_r}^{c_3}]],\qquad
 W=\prod_{r=1}^m b^rR_rb^{-r}.
\]
Here \(r\) runs through the entire list. Absorb the common conjugation by \(c_1\) into the basing path. Map \(G_0\) to the full rose by crossing ordinary handles and Hopf blocks along their edges, collapsing the remaining vertex piece. Call the map \(f\) and choose the boundary basepoint over the vertex. Mark the \(q_i\) by arbitrary group elements and all ordinary letters by the identity. Restrict to the grope.

Use basings for end generators inside the vertex piece, disjoint from ordinary handle cross-sections. The common starting disk and a path to the boundary basepoint can be taken in this piece. With column transport one can take inverse holonomy to evaluate based words multiplicatively in traversal order. This convention preserves the end ideals, and the list contains every inverse conjugator. The marking is the composite
\(\pi_1(\text{grope})\to\pi_1(G_0)\to F(q_i,h_0,h_+,h_-,b)\to\Gamma\).
The free group remembers ordinary handles even though their target images are trivial.

Let \(D\colon(\mathbb D,\partial\mathbb D)\to(G_0,\partial G_0)\) be a
continuous disk with this boundary and \(D^{-1}(\partial G_0)=\partial\mathbb D\).
For any pair \(x,y\) with \(D(x)=D(y)\), travel in the disk from the boundary
basepoint to \(x\), change sheets and return from \(y\). Its image under
\(f\) defines an element of the free group independently of path choices.
Delete all ordinary letters and freely reduce. Let \(T\) consist of the
resulting \textbf{nonempty} words for all ordered pairs. Thus \(T\) is inverse
closed. For a proper generic immersion with \(N\) double points, \(|T|\le2N\).

Even for a continuous disk \(T\) is finite. Lift \(fD\) to the universal
tree at the identity vertex. Its compact image lies in a ball of finite
radius \(R_0\). At a coincidence the full sheet word is the deck transformation
taking one lifted value to the other. It moves the root by at most \(2R_0\).
For markings trivial on the ordinary handles, triviality of marked sheet
changes implies that every word of \(T\) evaluates to \(1\).

An immersion in an embedded standard thickening supplied by
\cite[Definition~3.2]{PRT}
is the intended input. If its interior touches the ambient boundary, push
inward in a collar for a small time depending continuously on the disk
parameter, positive in the interior and zero on the boundary. To preserve
marked triviality first lift to the cover for the kernel of the marking.
The compact image is disjoint from every nonidentity deck translate by
the sheet condition. A relatively compact neighborhood can meet only finitely
many of its translates, so shrinking leaves a neighborhood disjoint
from all nonidentity translates. A sufficiently small homotopy stays there.
Claims counting \(N\) concern disks already proper and generic.

\section{The graph bound}

\textbf{Theorem B.} Let \(B=(V,E)\) be a finite graph immersed over the \(q\)-rose, meaning that outgoing signed labels at each vertex are distinct. Suppose no nonbacktracking path in \(B\), open or closed, reads a word of \(T\). Then \(|E|\le 2|V|\). It suffices to treat a connected graph with at least one edge.

First we separate the relations. The ends used at a vertex are precisely its incidences with the corresponding signed labels.

\textbf{Proof.} Add the \(h\)-loops at every \(v\in B\) and a stem
\[
 u(v,m)\longrightarrow\cdots\longrightarrow u(v,1)
 \longrightarrow u(v,0)=v
\]
with every arrow labelled \(b\). The result \(B'\) immerses in the full rose
since each vertex has at most one outgoing edge of each signed label.
Complete to a cover by filling missing signed slots with edges to fresh
vertices inductively. Its added parts are trees each attached at one point,
so every reduced path between vertices of \(B'\) lies in \(B'\).

Pull back the cover to \(G_0\). Retain the lift of the disk starting at
each \(u(v,r)\), \(1\le r\le m\). A coincidence of two lifted images,
including a self-coincidence, supplies a path in the covering graph between
their basepoints by following the two parameter paths. Its reduced word
is precisely the full sheet word in the original alphabet. Reduction keeps
both endpoints. The resulting path lies in \(B'\). Collapse the stems
and \(h\)-loops to obtain a path in \(B\), then reduce again. Because \(B\)
immerses in the \(q\)-rose, a nonempty result would read the corresponding
nonempty projected sheet word, contrary to avoidance of \(T\).
Thus the two basepoints lie over the same \(v\), and the projected
connecting loop is nullhomotopic there. This handles subwords \(q h q^{-1}\)
even though they can be nontrivial before projection.

Take a finite connected truncation containing \(B'\), the blocks touching
the finitely many compact disk images, the lifted boundary homotopies
from the knot to the displayed word and the corresponding paths, and a
buffer layer of neighboring blocks. Local finiteness ensures this is possible.
Keep each vertex block with its incident end-generator handles, the ordinary
edge handles and the Hopf blocks along the finite subgraph. Leave boundary
balls at omitted ordinary slots. At every omitted Hopf slot attach a product
2-handle along that end generator. Its longitude dies in the ambient space
and in the filled boundary, since the replacement solid torus meridian is
the old longitude, while the other generator identifies with the old bounding
meridian. Round away from all retained data. Call the result \(G\).

Each vertex block is a 1-handlebody on its end generators with ordinary
handles cut at their feet. Take the homotopy pushout of the vertex blocks
and contractible edge blocks along their disjoint attaching pieces, replacing
the vertex blocks by the corresponding roses and each solid torus by its
core. Gluing inclusions are cofibrations and the attaching maps in this
model are independent basis circles or points. Each end circle is coned
off independently. For a Hopf ball the two cone tips are joined across the
ball. The result has the homotopy type of the finite subgraph, hence of
\(B'\). Use \(p_0\colon G\to B\) collapsing added trees, stems and ordinary
loops, with the interval coordinate on each retained Hopf boundary collar
marked by an edge of \(B\) and constant at the appropriate vertex elsewhere
on the boundary.

The complementary boundary regions \(Q_v\) are connected and have free
fundamental groups on the ordinary \(h_j\) and the incidences of \(B\) at
\(v\). On a vertex piece each end meridian bounds in its own punctured
\(S^1\times S^2\) summand and the longitudes are independent free generators.
Removing ordinary handle feet, which are 3-balls, does not affect this.
Unmarked Hopf collars identify each longitude with the opposite bounding
meridian and kill both generators. The auxiliary graph after removal of the
marked edges and the \(h\)-loops is a forest, so it adds no stable letters
by van Kampen. Each retained ordinary loop contributes one free generator.
Inactive end longitudes vanish even when their basings vary.

The lift at depth \(r\) of \(W\) is a product of closed factors since
each \(R_j\) dies in the full rose. The path \(b^j\) reaches \(v\) exactly
when \(j=r\). For \(j<r\) it reaches a noncentral stem vertex and for
\(j>r\) it enters an added tree beyond \(v\). From either of these positions
an \(h\)-only path cannot reach a central vertex, since the only route to
one contains a \(b\)-edge. Thus all nonselected factors are trivial in
\(Q_v\). For \(j=r\) every conjugating word stays at the central vertex
and all active end-generator paths have the original basings there. Up to
the common stem basing the lifted boundary is exactly the required \(R_r\).

For each \(v\) choose a lift \(\widetilde v\) in the universal tree of \(B\).
Lift each disk's composition with \(p_0\) starting at the chosen lift of
its vertex. Its boundary is constant there. At every coincidence of images
the tree values agree by the null connecting-loop test above. This includes
coincidences involving any number of disks. The finite disjoint union of
parameter disks is compact and the image Hausdorff, so these lifts descend
continuously to the image. For each \(v\) contract along the unique tree
geodesics to \(\widetilde v\), keeping all boundary values fixed, and
project. Images belonging to different \(v\)'s are disjoint compact sets.

The homotopy on \(K=\partial G\cup\bigcup D_{v,r}\), with boundary fixed,
extends over \(G\) without a cofibration requirement on disk images.
On \((G\times\{0\})\cup(K\times[0,1])\) use this homotopy and the original
\(p_0\). As a finite graph \(B\) is a neighborhood retract in Euclidean
space. Extend coordinates by Tietze and retract on an open neighborhood
of this closed set. Choose a continuous time cutoff \(\chi\) equal to
one on \(K\) and supported inside the open set of points whose full time
segments lie in that neighborhood. Evaluation at \((x,t\chi(x))\) gives
the extension.

Finally take small intervals strictly inside the marked edges. Near their
boundary preimages restore the original interval-coordinate maps on a
thin collar, interpolating in slightly larger intervals. This is possible
by compactness and agreement on the boundary, and these neighborhoods
miss the disk images. Smooth the real coordinate maps on the interior
preimages by relative approximation, with a cutoff supported in the larger
intervals and unchanged on the restored collar. Taking the approximation
sufficiently close allows regular values in smaller intervals, where the
maps are smooth and their boundary restrictions are submersions.
Each level \(J_e\) is a compact cooriented smooth 3-manifold with one
boundary torus, allowing additional closed components. All lifted disks
miss the levels, so each selected relation holds in the appropriate component
of the cut manifold \(X\). The map used for cutting need not be a homotopy
equivalence and gives no triviality of ordinary holonomy on \(J_e\).
The graph homotopy type of \(G\) itself, used for the doubled cover in
\S{}3, is independent of that map.

\section{Marked flat deformations}

Let \(G\) be a connected oriented compact smooth four-manifold homotopy equivalent to a graph. Cut \(G\) along finitely many disjoint properly embedded cooriented compact three-manifolds \(J_e\) to obtain \(X\), allowing corners and rounding collars. Each \(J_e\) has boundary one torus \(T_e\), and may have closed components. The index set \(E\) is finite and nonempty. Each of the two copies of \(T_e\) in the cut boundary is attached to one region \(Q_v\), possibly the same region for both. These and the walls exhaust the boundary of \(X\). In coordinates of period one on \(T_e\), one coordinate circle bounds in \(Q_v\) and the other is a free generator up to basing and inversion. The roles of the two circles are interchanged on the opposite side. At each \(v\), the chosen based copies of the nonbounding circles extend to a free basis of \(\pi_1Q_v\).

On the graph model of \(G\) take the reference \(SL_2(\mathbb C)\)-system \(\rho\) with identity transports on \(B\) and matrices \(\operatorname{diag}(2,1/2), I+E_{12}, I+E_{21}\) on the \(h_0,h_+,h_-\) loops at each vertex. The end longitudes die in \(G\), so torus holonomies are trivial.

Write \(L=\mathfrak{sl}_2(\mathbb C)\) for the adjoint coefficient system, with the invariant trace pairing. All cohomology below uses \(L\). In the formal flat family on \(X\) constructed below, let \(N_v\) be the ideal in the flat quotient generated by the entries of the nonbounding circle holonomies minus one at \(Q_v\). 

We now construct algebraic restriction germs and formal potentials for the subsequent replacement and Frobenius argument. Write \(e^+,e^-\) for the two incidences, the choice of sign to be made. For some integers \(n_e\ge0\), \(D=\sum_e n_e\), there are wall coordinates \((x_e,y_e)\) with \(x_e\) a scalar and \(y_e\) an \(n_e\)-tuple. Vertex coordinates are \((x,t)\), where \(t\) is a \(D\)-tuple, with ideal \(\mathfrak r\subseteq\mathfrak m^2\) of flatness defects. Algebraic maps to each wall have the forms
\[
\iota_e^+=(x_e,Y_e^+(x,t)),\qquad
\iota_e^-=(0,Y_e^-(x,t)).
\]
Let \(C=(C_e^+,C_e^-)_e\) be independent internal tuples, \(\sigma\) interchange the two copies, and \(J=d_tY(0,0)\). We will construct formal scalar functions \(P_e\) of order at least three. Put
\[
\Psi(x,C)=\sum_e\big(P_e(x_e,C_e^+)-P_e(0,C_e^-)\big),
\qquad p_e(y)=\partial_xP_e(0,y).
\]
We will prove the following identities in \S{}\S{}3-4.
\[
\det[J\;\sigma J]\ne0,\qquad
((\partial_C\Psi)(x,Y))=\mathfrak r,\qquad
\Psi(x,Y)\in\mathfrak r^2.
\tag{1}
\]
The pullbacks of each wall's ideal \(K_e\) generated by its defects and torus holonomy deviations have cube in \(\mathfrak r\). Modulo \(\mathfrak r\), \(x_e\in N_{v(e^+)}\) and \(p_e(Y_e^-)\in N_{v(e^-)}\). Each potential has gradient in \(K_e\), with representatives for its gradient modulo every \(K_e^b\) in one fixed local étale chart ring.

\subsection*{Marking all components}

Mark a point on each \(T_e\) and one on \textbf{every} closed component of \(J_e\), making the set \(S_e\). Let \(P\subset X\) consist of both copies of every mark. Every component of \(X\) meets \(P\), since a component disjoint from the cut copies would already be a component of \(G\). Use
\[
U=H^1(X,P),\qquad W_e=H^1(J_e,S_e),\qquad W=\bigoplus_e W_e.
\]
In these relative groups a first-order deformation includes the frame at every mark, with the usual identification by isomorphisms preserving these frames. The frames on the two copies are independent parameters. Their reference values are taken identical by regluing.

Write \(r^\pm\) for restrictions. Glue two copies of \(X\) crosswise, positive to negative, at each wall. This gives a double cover \(\widehat G\) of \(G\) with all lifts \(\widehat S\) of the marks. It has graph homotopy type, so \(H^2(\widehat G,\widehat S)=H^3(\widehat G,\widehat S)=0\), including for the pulled-back system. The relative Mayer--Vietoris map
\[
(u,v)\longmapsto (r^+u-r^-v,\ r^-u-r^+v)
\]
is onto in degree one and bijective in degree two. Indeed the two pieces thicken to collar neighbourhoods whose intersection retracts as a pair to the two copies of \((\coprod J_e,\coprod S_e)\), and the local systems are identified by regluing. Taking sums and differences shows that \(r^++r^-\) and \(r^+-r^-\) both map \(U\) onto \(W\). In degree two the markings have no effect, so \(H^2(X)\) injects by the joint restrictions to the walls, by applying the displayed map to \((u,0)\).

Restriction from \(W_e\) to \(H^1(T_e)\) has the same image as ordinary restriction, by the sequence for \(S_e\subset J_e\). This image is its own annihilator for the symplectic form on \(L\oplus L\) given by the trace pairing and the torus orientation. In fact the boundary homomorphism \(H^1(T_e)\to H^2(J_e,T_e)\) is dual up to sign to restriction by Poincaré--Lefschetz duality. Thus the image has dimension three. One copy of the wall receives from \(U\) only first-axis values at the torus, since its second circle bounds in \(Q_v\). The other receives only second-axis values. The surjection \(r^++r^-\) forces the image to split as \(A_e\oplus B_e\), where \(B_e=A_e^\perp\). Interchange axes and sides so \(\dim A_e\ge2\), with \(+\) the first-axis side. Fix any complement \(A'_e\) to \(A_e\). Then \(B'_e=(A'_e)^\perp\) complements \(B_e\), even when \(A_e\) is degenerate.

Define \(K_e^{\rm tan}=\ker(W_e\to H^1(T_e))\), \(n_e=\dim K_e^{\rm tan}\). On the torus-bearing component \(J_e^0\), this kernel identifies with \(H^1(J_e^0,T_e)\) by the sequence of the triple \(*\subset T_e\subset J_e^0\), since \(H^0(T_e,*)=0\) and \(H^1(T_e,*)=H^1(T_e)\). On a closed component \(M\) the summand \(H^1(M,*)\) surjects onto \(H^1(M)\). In particular the kernel gives all the test classes for duality with \(H^2(J_e)\). It may have extra directions on closed components, and no equality \(n_e=\dim H^2(J_e)\) is required.

Choose an \(M_0=\dim W=3|E|+D\) dimensional plane \(U_0\subset U\) on which both \(r^++r^-\) and \(r^+-r^-\) are invertible. Each determinant on \(M_0\) columns is a nonzero polynomial by surjectivity, hence so is their product. On \(U_0\) the torus maps of the sum and the difference have the same kernel \(U_1\), since their two contributions use complementary axes. Both maps identify \(U_1\) with \(\bigoplus_e K_e^{\rm tan}\). For \(J=(r^+,r^-)|_{U_1}\) in internal coordinates, the sum and difference of the two output blocks show that \([J\;\sigma J]\) is invertible.

Switching the sides on any subset of the walls multiplies the corresponding coordinates of the difference map by \(-1\) and leaves the sum map unchanged. Thus surjectivity and the common plane work for the chosen signs.

\subsection*{Exact algebraic charts}

Use finite good covers with a chosen patch and parallel frame at every marked point, such that no chosen patch contains another mark. The patches may be open stars of a sufficiently fine triangulation, with marks as vertices. In the nerve choose a spanning forest rooted at the marked vertices, exactly one root per tree, obtained by growing from all roots simultaneously. In reference tree frames the transitions on its edges are identity. For varying \(SL_2\)-matrices on oriented edges with reverse equal to inverse, impose the same normalization. On flat cochains this is done by unique frame changes equal to the identity at the roots, algebraically using the tree paths. Infinitesimally this removes exactly the coboundaries of degree-zero cochains vanishing on the marks, since their values along forest edges determine such a cochain recursively. The tangent kernel of the triangle equations in this slice is the indicated relative cohomology.

As in OpenAI Lemma 3.4, use the traceless parts of triangle products minus identity as defects. For a product \((1+b)I+T\), \({\rm tr}(T)=0\), the determinant condition gives \(b(2+b)=-\det T\), so no scalar equation is lost. Let \(d\) denote the derivative of the defect map. Fix a projection onto its image and solve for a complement of the tangent kernel by setting the projected defect to zero, using the algebraic implicit function theorem. This produces an étale chart with all remaining defects of order at least two. Its flat locus over any complete local quotient gives the actual based flat cochains in these frames, by uniqueness of the solved coordinates. Restriction to a wall followed by its based normalization is obtained by finite transition words using the chosen patches at the seam points. The words are computed on fixed paths subdivided into patches, chosen once. On the flat quotient these give the based groupoid representation of the restriction, including its parallel frames at the marks. Off that quotient the words give algebraic lifts. The free coordinates of the wall chart thereby lift algebraically.

An obstruction fact survives every subsequent substitution of parameters. In the substituted chart write \(\mathfrak r\) for the actual defect ideal. For any nonzero functional on \(\mathfrak r/\mathfrak m\mathfrak r\), take \(\mathfrak s\subset\mathfrak r\) the preimage of its kernel and \(I=\mathfrak r/\mathfrak s\). Over the small extension with kernel \(I\), the defects are a nonzero cochain with zero projection on \({\rm im}\,d\), and \(\mathfrak m I=I^2=0\). Any correction of the edge matrices changes this cochain by an element of \({\rm im}\,d\), even off the forest slice, since removed infinitesimal gauge directions are killed by \(d\). General linear corrections have the same property after traceless projection. Thus no flat lift exists, even one allowing arbitrary choices of frames.

Use the whole tangent space \(W_e\) on each wall. For the two boundary holonomies at its mark write \(H_\theta,H_\eta\), and let the superscript \(0\) denote traceless part. Use as the three slope coordinates
\[
u_e={\rm pr}_{A_e}H_\theta^0,\qquad v_e={\rm pr}_{B_e}H_\eta^0,
\]
with the projections along \(A'_e,B'_e\). Their derivatives give the joint torus map. Complete them by internal coordinates \(y_e\). On \(X\) use the plane \(U_0\) above, then take \(u_e\) of each positive restriction and \(v_e\) of each negative restriction as coordinates, completing by \(t\). Their derivatives have independent rows by the sum and difference argument. The opposite coordinates can be lifted as identically zero since the corresponding circles bound. All coordinate changes are étale near the reference point.

Fix \(0\ne l_e\in A_e\) and make the substitution \(u_e=x_e l_e,\ v_e=0\) on the wall and the vertex charts. This gives the asserted \(\iota_e^\pm\) and preserves the paired tangent property because the \(t\)-directions still parametrize \(U_1\). On the entire restricted wall chart put \(U_\theta=-\log H_\theta,\ V_\eta=-\log H_\eta\). Cayley--Hamilton makes the traceless logarithm a scalar series times the traceless part of the matrix, since the determinant is one. Thus
\[
{\rm pr}_{A_e}U_\theta=f_e(x_e,y_e)x_e l_e,\qquad
V_\eta\in B'_e=(A'_e)^\perp,\qquad
V_\eta=O(\mathfrak m_e^2).
\tag{2}
\]
The last assertion uses that the full linear torus image on the second axis lies in \(B_e\). In particular \(U_\theta\) and its internal derivatives at \(x_e=0\) take values in \(A'_e\).

\subsection*{Relations in the flat quotient}

Use at every \(Q_v\) the three reference matrices chosen above. In a common based frame the diagonal adjoint has eigenvalues \(4,1,1/4\) on the standard \(E,H,F\) basis. The three spectral projectors are polynomials of degree at most two in it. Between any two distinct lines one of the upper and lower unipotent adjoints has nonzero matrix coefficient by direct multiplication. Hence the reference adjoints of words of length at most five span all rank-one operators, as in OpenAI Lemma 3.7.

By \S{}2 all relations \([z_1^{c_1},[z_2^{c_2},z_3^{c_3}]]=1\) hold in \(X\) at \(v\), with arbitrary end generators, allowing repetitions, and independently chosen such words. Modulo \(\mathfrak mN_v^3\) in the flat quotient these are the double Lie brackets of the traceless deviations conjugated by the reference adjoints. Higher deviations and changes to conjugators vanish at that order, and the scalar parts of deviations are quadratic by the determinant condition. Trilinearity permits replacing the three adjoints by arbitrary independent rank-one maps landing respectively in \(E,H,F\). Since \([E,[H,F]]\ne0\), every monomial generating \(N_v^3\) vanishes modulo \(\mathfrak mN_v^3\). Nakayama gives \(N_v^3=0\).

Each wall defect vanishes modulo \(\mathfrak r\) and the torus coordinates are one trivial holonomy and one end up to basing. Thus each pullback of \(K_e\) is contained modulo \(\mathfrak r\) in the corresponding \(N_v\). Its cube lies in \(\mathfrak r\).

\section{The relative Chern--Simons calculation}

Use \(a_e=x_e\) for the scalar from now on. Set \(R=\mathbb C[[a,t]]\), with maximal ideal \(\mathfrak m\). On one wall drop \(e\) from the notation and write \(U=U_\theta,\ V=V_\eta\). Orient the wall \(J\) as its positive copy, and set \(\epsilon=\int_T d\theta\wedge d\eta\) with the boundary orientation and period-one coordinates. Use a parallel reference frame on the torus. Let \(S_e\) in this section denote the fixed local étale ring of the wall chart in \(a_e,y_e\).

Write \(\mathfrak d\) for its triangle defect ideal, \(K_e=(\mathfrak d,H_\theta-1,H_\eta-1)\) entrywise, and use the convention that parallel transport for \(d+A\) solves \(\dot w=-A(\dot\gamma)w\).

All identities of smooth formal forms may be taken modulo every maximal ideal power first. For membership in a scalar ideal use its extension in each such truncation and pass to the limit. Smooth differentiation along the manifold, integration and multiplication preserve these assertions. Parameter differentiation may lower the power of an ideal by one.

Write \(g_{ij}\) for algebraic transitions on a finite good cover, with \(g_{ij}g_{jk}=g_{ik}\) modulo \(\mathfrak d\). Use smooth \(\phi_i\) supported inside the patches with \(\sum\phi_i^2=1\). The block matrix \(M_{ij}=\phi_i\phi_j g_{ij}\) is idempotent modulo \(\mathfrak d\), hence the formal matrix
\[
 E=\tfrac12(1+(2M-1)(1+4(M^2-M))^{-1/2})
\]
is idempotent because everything is a series in \(M\). On patch \(i\), use the two columns \(S_i=E(\phi_jg_{ji})_j\). The row \(W_i=(\phi_jg_{ij})_j\) satisfies \(W_i S_i=1\) modulo \(\mathfrak d\), and \(S_i W_i=E\) there. Thus the columns frame the image of \(E\) formally, with left inverse \((W_iS_i)^{-1}W_i\). This follows also by reducing at zero where the image has rank two. Blend the trivial connections of those frames, including in parameter directions, with a smooth partition of unity. Its fibre connection reduces to the original flat system since \(S_j=S_i g_{ij}\) modulo \(\mathfrak d\) and the transitions are constant in the manifold coordinates.

Set \(U=-\log H_\theta,\ V=-\log H_\eta\). On the torus collar prescribe the total connection form \(U\,d\theta+V\,d\eta\), with zero components in the parameter directions. In the flat reduction the holonomies commute. Thus the parallel frame on the universal cover of the collar from the based frame, multiplied on the right by \(\exp(\theta U+\eta V)\), descends and has precisely this fibre form. On a finite cover of the collar, lift the parallel frames by transition words from the marked point and use the same exponentials in local lifts of the circle coordinates. These frames agree modulo \(\mathfrak d\), so their partition average is an actual formal frame. Interpolate the prescribed connection in this frame with the previous one by a collar cutoff. It preserves the flat fibre reduction and gives the prescribed total form on a smaller collar.

Identify the formal bundle with its reference \(E_0=\operatorname{im}E(0)\) by applying \(E\) to \(E_0\). This map is invertible at zero and hence formally. Its discrepancy from the collar identification by the chosen frames is identity at zero. Interpolating that endomorphism with the identity by another cutoff gives an identification agreeing with the desired one near \(T\). The resulting fibre connection \(\nabla\) on the fixed bundle reduces at zero to \(\nabla_0\). It has curvature \(F\) in \(\mathfrak d\). The relative construction never extends a parallel frame from the boundary into the interior.

The same construction on \(X\), omitting the collar prescription, gives a fibre connection \(\nabla_X\) on its fixed reference bundle. Make \(F_X\) traceless by lifting the parallel determinant section modulo \(\mathfrak r\) through local lifts and a partition of unity. Its connection one-form \(\alpha\) belongs to \(\mathfrak r\). Subtract \(\frac12\alpha\,1\) from \(\nabla_X\). This preserves the reduction.

\subsection*{Variation and fixed-ring jets}

Let \(b=\nabla-\nabla_0\) and \(D_0\) be the exterior covariant differential on endomorphisms. The global relative form
\[
 \tau_0(\nabla)=\operatorname{tr}(b\wedge D_0b+\tfrac23 b^3)
\]
satisfies \(d\tau_0=\operatorname{tr}(F^2)\) and
\[
 \delta\tau_0=2\operatorname{tr}(\delta b\wedge F)-d\operatorname{tr}(b\wedge\delta b).
\]
Indeed \(F=D_0b+b^2\), \(D_0^2=0\), and cyclic trace has the exterior signs, in particular \(\operatorname{tr}b^4=0\). On the restricted chart use
\[
 P_e=\int_J\tau_0(\nabla)+\epsilon\operatorname{tr}(UV).
\]
The boundary term is \(-\epsilon\operatorname{tr}(U\delta V-V\delta U)\). The correction therefore gives
\[
 \delta P_e=2\int_J\operatorname{tr}(\delta b\wedge F)+2\epsilon\operatorname{tr}(V\delta U). \tag{3}
\]
By Cayley--Hamilton, the logarithm of an \(SL_2\) matrix at identity is a scalar series times its traceless part. Indeed each term is a linear combination of \(1,H^0\) and \(\operatorname{tr}\log H=0\). Thus \(U\bmod A'\) is a scalar multiple of \(a l\) and \(V\in B'=(A')^\perp\) identically. Its linear term is also in \(B\) by the tangent image, hence zero. Both \(V\) and \(F\) have order at least two. Formula (3) puts all derivatives in \(K_e\widehat S_e\) and in the square of the maximal ideal. Since \(b(0)=0\), the potential has order at least three.

Here is the jet argument in detail. In (3), replace \(\delta b\) by the mixed curvature \(\delta b-D_\nabla\Gamma_\delta\), where \(\Gamma\) is the parameter component of the total connection in the fixed bundle identification. By Bianchi the difference of integrands is \(d\operatorname{tr}(\Gamma_\delta F)\), giving zero since \(\Gamma=0\) on the collar. Both curvature factors now transform tensorially under changes of frame. Compute them in the patch frames \(S_i\). Modulo \(K_e^{j+1}\), the series for \(E\) and \((W_iS_i)^{-1}\) truncate, as do the collar logarithms and exponentials. In local frames the averaged collar frame is the product of a chosen local lift with an identity modulo \(\mathfrak d\) matrix. Its inverse is therefore also obtained by finite operations, since the chosen lift uses invertible transition words and a matrix exponential with known inverse. Frame changes between the \(S_i\) use their displayed left inverses. Every resulting expression is a finite sum of smooth coefficients times elements of \(S_e\) modulo \(K_e^{j+1}\). Mixed curvature takes only one parameter derivative of these expressions. Parameter derivatives preserve the étale ring and lose at most one ideal power. Hence after integrating with a fixed partition on the compact wall all first derivatives in (3) have representatives in \(S_e\) modulo \(K_e^j\). Integration is legitimate in the formal topology by working at finite maximal ideal powers, then using closedness of ideals in \(\widehat S_e\). The identification with \(E_0\) itself need have no fixed-ring jet property.

\subsection*{Detecting the defect ideal}

For an internal variation \(\delta_y\), on the negative copy \(a=0\) implies \(\delta_y U\in A'\) identically. The boundary term of (3) vanishes. On the positive copy \(V\) belongs after pullback to \(\mathfrak r\), as \(\eta\) bounds. The constant term of \(\delta_y U\) is zero by the internal tangent condition. Thus the boundary term belongs to \(\mathfrak m\mathfrak r\). The bulk terms are in \(\mathfrak r\) by flatness over \(R/\mathfrak r\). Also, at \(a=0\), \(\partial_aP_e\) after negative substitution lies modulo \(\mathfrak r\) in the end ideal, since \(V\) does so and the bulk term vanishes. On the positive copy \(a_e\) belongs modulo \(\mathfrak r\) to the end ideal by its holonomy definition.

Suppose some nonzero functional on \(\mathfrak r/\mathfrak m\mathfrak r\) kills the internal derivatives. Over \(R/\mathfrak s\) the remaining ideal \(I=\mathfrak r/\mathfrak s\) is killed by \(\mathfrak m\) and square-zero. The curvature \(F_X\) is a closed traceless two-form for the reference differential with coefficients in \(I\), by Bianchi. Its restriction and the wall curvature define the same cohomology class in the endomorphism system. Indeed the flat identifications modulo \(I\) lift smoothly by local lifts and a partition, and the discrepancy between connections is in \(I\), so the curvatures differ by an exact reference form.

The internal derivatives \(\delta_y b(0)\) are closed by the absence of linear terms in the defect and have zero tangential restriction to \(T\). Their traceless parts span \(H^1(J,T;L)\). In fact transport variation along any path is, in parallel frames, minus integration of \(\delta_y b(0)\). Its based class on the torus-bearing component therefore agrees up to the common sign convention with the prescribed tangent. An exact based variation of zero tangential restriction has a primitive vanishing at \(*\), which then vanishes on the connected \(T\). Closed components use ordinary de Rham classes and any extra frame directions there may be discarded for this pairing. This explains the importance of preserving the collar frame in the construction. Scalar parts do not pair with the traceless curvature class.

Consequently (3) modulo \(\mathfrak s\) pairs every wall restriction of the vertex class to zero against all relative classes. Poincaré--Lefschetz duality using the trace pairing kills each restriction. The degree-two injection kills the vertex class. Choose a traceless \(I\)-valued primitive of \(F_X\) and subtract it from the vertex connection. Because \(I\mathfrak m=I^2=0\), this yields a flat lift, still preserving the determinant. Lift the old local frames at one point of each contractible patch with the prescribed determinant and continue by parallel transport. Their transitions form a lift of the old cocycle, contrary to the small-extension argument in \S{}3. Thus the internal derivatives generate \(\mathfrak r/\mathfrak m\mathfrak r\) and Nakayama gives the first ideal identity in (1).

One can do this obstruction test over a finite-dimensional algebra. In \(R/(\mathfrak m\mathfrak r)\) the images of the powers of the maximal ideal intersect the finite-dimensional subspace \(\mathfrak r/\mathfrak m\mathfrak r\) in a descending sequence with zero intersection by Krull intersection. Hence this subspace injects into a sufficiently high truncation. The same holds for the one-dimensional ideal in \(R/\mathfrak s\). The lifted cochain argument there uses only ordinary differential forms with finite-dimensional coefficients.

\subsection*{Gluing and the square of the ideal}

Pull the wall connections back to \(R\). On a positive piece vary \(\nabla\) by subtracting \(u\chi V\,d\eta\), with \(0\le u\le1\) and smooth collar cutoff \(\chi=1\) near \(T\). On a negative piece subtract \(u\chi U\,d\theta\). Both changes are in \(\mathfrak r\) since the indicated circles bound, hence all intermediate curvatures are in \(\mathfrak r\). Use (3) with the actual changing boundary coefficients, which is valid for any such path of connections. On the positive path \(U\) is fixed. On the negative path \(U\in A'\) and \(V\in(A')^\perp\), so the trace pairing with the varying \(U\) is zero. The polarized values change by elements of \(\mathfrak r^2\), and at the end their corrections vanish. The collar forms are now pure, each a matrix times a single fixed differential.

On \(Q_v\), choose lifts to \(R\) of transports from a basepoint to its seam points. Give each longitude the pure collar holonomy conjugated by the lifted transport, lifting any other free generator arbitrarily. This is an exact flat representation lifting the given reduction. Realize it by the associated flat bundle, identifying its reference with the original one. Parallel continuation starting at the chosen seam points and multiplication by the appropriate single exponential give the prescribed pure forms on all collars. These identifications with the fixed reference bundle on collars extend over \(Q_v\) formally. Indeed lift the reference identification by local lifts and a partition, then interpolate its discrepancies, all identity at zero, with cutoffs on the disjoint collars. No topological extension of a new nontrivial reference map is involved. The relative integral on \(Q_v\) is zero since it vanishes at zero and its parameter derivatives vanish by flatness and purity on each torus.

The modified wall and \(Q_v\) connections on the fixed reference now glue to a connection \(\nabla_b\) on the closed \(\partial X\). Its curvature lies in \(\mathfrak r\). Over \(R/\mathfrak r\) it is isomorphic to the vertex restriction by a gauge equal to identity at zero. Indeed the seam transports were lifted from exactly those comparing the vertex and based wall frames. The comparisons on the pieces therefore agree at each seam point and by parallel continuation on the entire collar. Closed wall components compare separately. Lift this gauge to \(R\) by local lifts and a partition of unity. It is invertible because it is identity at zero.

On a closed three-manifold the relative integral is invariant under any parameter-dependent gauge \(g\) equal to identity at zero. Its derivative changes by
\[
 2\int d\operatorname{tr}\big((g^{-1}\delta g)F_{\nabla^g}\big)=0
\]
by Bianchi, and at zero the integrals agree. Altering a connection of curvature in \(\mathfrak r\) by a one-form in \(\mathfrak r\) changes the integral by an element of \(\mathfrak r^2\) by linear interpolation and the variation formula. Apply these two facts to \(\nabla_b\) and the vertex restriction. Since \(\partial X\) uses opposite orientations on the wall copies,
\[
 \Psi(a,Y)\equiv\int_{\partial X}\tau_0(\nabla_b)
 \equiv\int_{\partial X}\tau_0(\nabla_X)
 =\int_X\operatorname{tr}(F_X\wedge F_X)
 \equiv0\pmod{\mathfrak r^2}.
\]
This proves the asserted identities without a restriction on interior wall holonomy.

\section{From formal integrals to finite characteristic}

By (3), \(p_e(Y_e^-)\) is in the negative end ideal modulo \(\mathfrak r\), and \(a_e\) is in the positive one. Every product of three incidence labels at one vertex, including mixed signs, therefore lies in \(\mathfrak r\).

\subsection*{Approximating each potential}

Here \(A=S_e\) is the smooth local étale complex chart with completed ring \(B\), \(K=K_e\), \(P=P_e\). We know \(\partial P\in KB\) and that each partial derivative modulo every \(K^jB\) comes from \(A\).

For a single \(A,B,K,P\) as above and any \(m\ge1\), there exists \(Q\in A\) with \(P-Q\in K^m B\). The following proof uses standard Noetherian local algebra and spelling out the differential test avoids a smoothness assumption on the reduced support.

Let \(I=\sqrt K\). Then \(B/IB\) is reduced. One proof applies Noether normalization to each domain component of the reduced finite-type germ \(A/I\), using flatness of completion to preserve the injection into their finite product. For a domain component take a finitely generated domain before localizing at the selected closed point. It is finite torsion-free over a polynomial subring. Base change to the completion of the polynomial ring at the point below is flat and leaves it embedded in the generic fibre after extension to the fraction field of that completion. This fibre is reduced by separability in characteristic zero. The finite algebra over the complete local ring is the product of the completions at the finitely many points over the base point, by the Chinese remainder theorem and equivalence of the base-ideal and radical topologies. The desired completion is one of these factors.

We show \(P-P(0)\in IB\) directly. Otherwise this difference has a nonzero image \(b\) on a complete local domain component \(T\) of \(B/IB\). In dimension \(d\ge1\), include \(b\) in a system of parameters \((b,w_2,\ldots,w_d)\), possible since quotienting by a nonzero element drops dimension by at least one. The map \(\mathbb C[[u_1,\ldots,u_d]]\to T\) taking \(u\) to those parameters is finite by lifting a basis modulo their ideal and expanding recursively using completeness. Its kernel is zero by dimension. The derivation \(\partial_{u_1}\) extends to the finite separable fraction field extension. There is a single \(0\ne c\in T\) with \(D(T)\subset c^{-1}T\), by clearing denominators of the derivatives of finitely many module generators. If \(\mathfrak n\) is the maximal ideal, Leibniz gives \(D(\mathfrak n^r)\subset c^{-1}\mathfrak n^{r-1}\) for \(r\ge1\). The formal chain rule therefore holds by continuity. But \(D(b)=1\) while every term of \(\sum_j (\partial_jP)D(x_j)\) vanishes in the fraction field. This proves the assertion.

For each \(s\ge0\) use
\[
T_s=(A/I)[h_1,\ldots,h_n]/(h)^{s+1},
\qquad \tau_s(f)=\sum_{|\alpha|\le s}\frac{\partial^\alpha f\bmod I}{\alpha!}h^\alpha.
\]
Equip \(T_s\) with its \(A\)-module structure through \(\tau_s\). It is finite, since the filtration by powers of \((h)\) has finite graded pieces with the usual scalar action. Completion is coefficientwise because the ideals generated by the shifted and unshifted maximal ideals agree after adding the nilpotent ideal \((h)\), hence their powers give the same topology. The completed \(\tau_s\) is the same formula on \(B\). Its value on \(P\) already belongs to \(T_s\). The zeroth coefficient is \(P(0)\) by the preceding paragraph. The others are computed by differentiating a first-derivative representative modulo \(K^s\) at most \(s-1\) times. By faithful flatness and exactness of completion on finite modules, the class of this tuple in \(\operatorname{coker}\tau_s\) is zero. Thus it is the tuple of one \(Q\in A\).

Choose \(s\) as follows. For each primary component \(U\) of \(K^m\) with radical \(\mathfrak p\), require \(\mathfrak p^{s+1}\subset U\). If \(f\in\ker\tau_s\), then \(f\in\mathfrak p^{s+1}A_{\mathfrak p}\). Indeed the cotangent space of the regular ring \(A_{\mathfrak p}\) maps injectively to \(\Omega_{A/\mathbb C}\otimes\kappa(\mathfrak p)\) by the conormal sequence and dimensions. The middle dimension is \(n\), the last is \(\operatorname{trdeg}_{\mathbb C}\kappa(\mathfrak p)=n-\operatorname{ht}\mathfrak p\), and the first is \(\operatorname{ht}\mathfrak p\). The coordinate derivatives thus supply every direction on the cotangent space by linear combination. A leading form of order \(r\le s\) in the regular local ring would have some nonzero \(r\)-fold such derivative modulo the maximal ideal, by the polynomial associated graded ring and characteristic zero. Terms differentiating coefficients of the chosen linear combinations only involve lower derivatives, all zero modulo \(\mathfrak p\). This contradicts \(\tau_s(f)=0\). Contracting the localized primary ideals back gives \(\ker\tau_s\subset K^m\), also for embedded components. Exactness of completion now gives \(P-Q\in(\ker\tau_s)B\subset K^mB\).

\subsection*{Algebraic correction}

Let \(z=(a,t)\), \(v=(\partial_C\Psi)(a,Y)\) as a column, and \(L_i^\pm\) denote the extended pullbacks of \(K_i\) into \(R\). Each \(L=L_i^\pm\) satisfies \(L^3\subset\mathfrak r\).

Apply the preceding approximation with \(m=6\) independently on each wall. The changed values on either copy differ by elements of \(L^6\subset\mathfrak r^2\), and the first derivatives, taken \textbf{before} substitution, differ by elements of \(L^5\subset\mathfrak m^2\mathfrak r\) for the corresponding \(L=L_i^\pm\). Cubic order is preserved. Nakayama gives the same restricted gradient ideal. Each \(p_i(Y_i^-)\) is unchanged modulo that ideal, preserving all the prescribed polynomial memberships. Use the same notation for the new algebraic data.

In a common local étale chart in \(z\) there is an algebraic matrix \(b\) such that \(\Psi(a,Y)=v^{\mathsf T} b v\), by faithful flatness of completion contracting the ideal \((v)^2\). Introduce a new column \(\delta\) of the same size as \(C\). In an étale chart in \((z,\delta)\) one has
\[
\Psi(a,Y+\delta)-\Psi(a,Y)-\delta^{\mathsf T}v
=\delta^{\mathsf T}H(z,\delta)\delta,\qquad H(0,0)=0.
\]
Indeed in the completion the difference lies in the product of the maximal ideal with \((\delta)^2\) by the cubic order and Taylor expansion. Contract this product ideal, giving the asserted algebraic \(H\). For an unknown square matrix \(B_0\) solve
\[
B_0+b+B_0^{\mathsf T}H(z,B_0v)B_0=0,\qquad B_0(0)=-b(0).
\]
At the indicated point the derivative in \(B_0\) is the identity since \(v(0)=0\) and \(H(0,0)=0\). Including the étale presentations of the entries gives an invertible block Jacobian by elimination. The implicit function theorem in étale coordinates therefore gives an \textbf{algebraic} \(B_0\). Put \(Y'=Y+B_0v\). The Taylor identity now gives \(\Psi(a,Y')=0\) since \(v^{\mathsf T}B_0^{\mathsf T}v=v^{\mathsf T}B_0v\). The tangent is fixed because \(v\) has order at least two. The gradient at \(Y'\) differs from \(v\) by a matrix of positive order times \(v\) since the Hessian vanishes at the origin, so it generates the same ideal. Every \(p_i(Y_i^{\prime-})\) agrees with \(p_i(Y_i^-)\) modulo that ideal. Faithful flatness contracts all prescribed memberships to a common étale chart with algebraic witnesses. If \(C\) is empty the value was already zero and this step is vacuous.

\subsection*{Coefficients}

There are now only finitely many algebraic germs needed, including the membership witnesses. For each choose a polynomial implicit presentation \(F(x,w)=0\) at \(w(0)=c\) with invertible \(F_w(0,c)\), introducing reciprocal variables for any regular-function denominators. Adjoin to \(\mathbb Z\) inside \(\mathbb C\) the coefficients of these finitely many presentations and the specified polynomial tests, the \(c\)'s, the inverse initial Jacobian determinants, and the inverse prescribed tangent determinant. The homogeneous recursion for \(w\) at each positive degree uses the same invertible constant matrix \(F_w(0,c)\). Every coefficient therefore lies in this finitely generated ring. Formal differentiation and centered substitution preserve it. In particular the corrected identities, including membership witnesses, hold over this ring.

Rationalize and take a maximal ideal to get a number-field point by Zariski's lemma. The images of the original finite list of generators lie in a localization of the ring of integers with only finitely many primes inverted. Reduce at any prime above a sufficiently large rational prime. Every required identity specializes coefficientwise, and the tangent determinant remains invertible. This proves the conclusion.

\section{A residue pairing assigns every edge to an endpoint}

The following algebraic lemma applies to the specialized data with one scalar per edge. We allow additional slope coordinates in the lemma.

Let \(B=(V,E)\) be a finite multigraph. Label the two incidences of each edge \(+\) and \(-\), even for loops. Work over any field \(k\) of positive characteristic \(\ell\). For each edge take variables \(a_e\) of positive length, an internal block \(y_e\) of length \(n_e\ge0\), and a formal power series \(P_e(a_e,y_e)\) of order at least three. Put \(D=\sum_e n_e\). Write \(C\) for the two copies \(C_e^+,C_e^-\) of each internal block, and \(\sigma\) for interchanging all pairs. Define
\[
 \Psi(a,C)=\sum_e \big(P_e(a_e,C_e^+)-P_e(0,C_e^-)\big),
 \qquad p_e(y)=\partial_{a_{e,1}}P_e(0,y).
\]
Suppose \(Y(a,t)\), with \(D\) variables \(t\), is a \(2D\)-tuple of formal series of zero constant term and
\[
 \Psi(a,Y(a,t))=0,\qquad
 \det[J\ \sigma J]\ne0,\qquad J=\partial_tY(0,0).
\]
In \(k[[a,t]]\) let \(I\) be the ideal generated by \((\partial_C\Psi)(a,Y)\). Label each incidence by
\[
 f_{e,+}=a_{e,1},\qquad f_{e,-}=p_e(Y_e^-).
\]
Assume the product of the labels of \textbf{any three distinct incidences at a vertex}, including mixed signs, belongs to \(I\).

\textbf{Theorem.} Each edge can be assigned to one of its two endpoints with no vertex receiving more than two edges. In particular every edge subset \(E'\) satisfies \(|E'|\le 2|V(E')|\), where \(V(E')\) denotes its endpoint set. Conversely, given such an assignment and the freedom to label its incidences, one can choose internal block sizes and series satisfying the data for any prescribed positive lengths of the \(a_e\).

\subsection*{Finite vector spaces and two successive differentials}

Use the ring \(T=k[[C]]/(C_j^\ell)_j\), the free exterior algebra \(\Omega=T\otimes\bigwedge\langle dC_j\rangle\), and \(F=\Psi(0,C)\). Ordinary differentiation \(d\) descends. Let \(\delta=dF\wedge\), let \(H=H(\Omega,\delta)\), and write \(\mathcal D\) for the differential induced on \(H\) by \(d\). Define \(W=H(H,\mathcal D)\).

Pair forms by the coefficient in their wedge product of \(\prod C_j^{\ell-1}\) times the ordered volume form. This residue is zero on \(d\)-boundaries by differentiation of monomials. The pairing is perfect, by complementary monomials and exterior indices. At both successive stages the pairing remains perfect. In fact \(\delta\) is graded self-adjoint and \(d\) is graded skew-adjoint under integration by parts. Thus each differential has image equal to the annihilator of its kernel, by finite-dimensional duality. The pairings descend successively. We never need a product on Koszul cohomology.

Both \(H\) and \(W\) factor as graded tensor products over the separate internal blocks by the Künneth formula over a field. The pairings factor up to the usual exterior signs. For the two blocks of an edge the differential \(\delta_e\) differs only by sign, so the two \(H_e\), and likewise \(W_e\), are canonically identified. The argument includes empty blocks, where both vector spaces equal \(k\).

On \(H_e\), write \(S\) for multiplication by \(p_e\) and \(M=\mathcal D S-S\mathcal D\), induced by \(dp_e\wedge\). Here \(S\) need not descend to \(W_e\). Put
\[
 K_e=\operatorname{image}(\ker\mathcal D\cap\ker M\longrightarrow W_e).
\]
There are two useful types of vectors. We use the perfect pairing on \(H_e\) first and the one on \(W_e\) afterwards.

\par\noindent\textbf{1.} A class in \(K_e\) has a representative \(x\) in the positive Koszul complex which deforms through the perturbation \(\delta_e+s\,dp_e\wedge\) over \(s^2=0\). Indeed \(dp_e\wedge x\) is a Koszul boundary so take \(x+s x'\) with \(\delta_e x'=-dp_e\wedge x\).
\par\noindent\textbf{2.} Every class in \(K_e^\perp\) has a representative \(p_e\,u\) in the negative Koszul complex with \(u\) a Koszul cycle. To see this take a \(\mathcal D\)-cycle \(b\) in \(H_e\) representing the class. It annihilates \(\ker\mathcal D\cap\ker M\). By perfectness on \(H_e\) and graded adjointness of \(dp_e\wedge\),
\[
 b\in\operatorname{im}M+\operatorname{im}\mathcal D,\qquad
 b=M y+\mathcal D z=\mathcal D(S y+z)-S\mathcal D y.
\]
Consequently \(-S\mathcal D y\) is a \(\mathcal D\)-cycle representing the same class. Take \(u\) representing \(-\mathcal D y\) at the Koszul level.

The two properties need not hold for arbitrary Koszul representatives. Passing through \(W_e\) makes the changes of representative legitimate.

\subsection*{The normal class and its probes}

Choose complementary columns \(L\) for \(J\), and write \(C=Y(0,t)+L u\) in formal coordinates. These coordinates and their inverses preserve Frobenius ideals. Put
\[
 \alpha=\left(\prod_{j=1}^D u_j^{\ell-1}\right)du_1\wedge\cdots\wedge du_D.
\]
This is \(d\)-closed. Since \(F\) vanishes at \(u=0\), its tangential derivatives are in \((u)\), while each normal differential wedges to zero. Thus \(\alpha\) is a Koszul cycle, giving a class \(A\in W\). Coordinate exchange takes \(F\) to \(-F\), so \(\sigma\alpha\) also defines a class. Their pairing is nonzero, because the \(u\)'s and their exchanged tuple together form coordinates by the determinant hypothesis. The product of the highest powers of those coordinates spans the one-dimensional socle, and the volume Jacobian is a unit.

For each edge choose a homogeneous basis \(b_i\) of \(W_e\) whose first \(r_e=\dim K_e\) elements span \(K_e\). Use its residue-dual basis \(b^i\), so \(b^i\in K_e^\perp\) when \(i>r_e\). Expand \(A\) in the product basis
\[
 A=\sum_{I,J'} c_{I,J'}\bigotimes_e (b^{i_e}\otimes b_{j_e}),
\]
with positive factors first within each pair. Graded symmetry introduces only signs. Because \(\langle A,\sigma A\rangle\ne0\), there exist \(I,J'\) with \(c_{I,J'} c_{J',I}\ne0\). Indeed the exchange and the dual bases force exactly these two index matches in each nonzero pairing. For every nonzero coefficient, the tensor
\[
 k_{I,J'}=\bigotimes_e (b_{i_e}\otimes b^{j_e})
\]
pairs nontrivially with \(A\). Say that it selects the positive incidence when \(i_e\le r_e\) and the negative incidence when \(j_e>r_e\).

\textbf{Claim.} No such tensor selects three incidences at one vertex.

Choose three selected incidences at a vertex, with their positive and negative edge sets \(P,N\). An edge can belong to both sets if it is a loop. Put
\[
 R=k[s_e:e\in P]/(s_e^2:e\in P),\qquad w=\prod_{e\in P}s_e.
\]
Empty \(P\) means \(R=k\), \(w=1\). Set \(a_{e,1}=s_e\) for \(e\in P\) and all other slope variables to zero. The new potential is \(F_s=F+\sum_{e\in P}s_ep_e(C_e^+)\), and let \(\delta_s=d_C F_s\wedge\). The new graph still lies in \(F_s=0\). Use \(C=Y(a(s),t)+L u\) to define the moving normal form \(\alpha_s\) over \(R\). This is legitimate by formal inversion keeping \(s\) fixed. Constant shifts in \((s_e)_e\) have zero \(\ell\)-th power, so the transformations in both directions preserve the Frobenius ideals. As before \(\delta_s\alpha_s=0\), and the normal ideal kills \(\alpha_s\).

The mixed product hypothesis gives
\[
 w\prod_{e\in N} p_e(Y_e^-(a(s),t))\in
 ((\partial_C F_s)(Y(a(s),t))).
\]
Lift the witnesses in the tangential coordinates. Differences away from the graph lie in the normal ideal. By the contraction identity \(\delta_s\iota_j+\iota_j\delta_s=\partial_{C_j}F_s\), this yields
\[
 w\left(\prod_{e\in N}p_e(C_e^-)\right)\alpha_s=\delta_s\eta_s .
\]
Use property 1 on the selected positive blocks, property 2 on the selected negative blocks, and arbitrary cycle representatives of the indicated classes on the rest. Strip off the displayed factors \(p_e\) on the selected negative blocks. Tensoring the remaining representatives gives a \(\delta_s\)-cycle \(\kappa_s\), since each individual differential acts on its own block. After restoring the factors and reducing at \(s=0\), it represents \(k_{I,J'}\) at the two successive stages.

Wedge the last equation with \(\kappa_s\) and take residue over \(R\). The right side is zero since \(\kappa_s\) is a cycle. The left side is \(w\) times a scalar with nonzero residue in \(k\) by the pairing of \(A\) with the probe. This is impossible because \(w\ne0\). This proves the claim.

\subsection*{Counting and sharpness}

Use the two probes corresponding to \(c_{I,J'}\) and \(c_{J',I}\), counting the probe twice if the two coincide. Their combined number of selections for each edge is
\[
 [i_e\le r_e]+[j_e>r_e]+[j_e\le r_e]+[i_e>r_e]=2.
\]
Both selections may go to the same endpoint. Any subset of edges therefore has twice its cardinality at most four times the number of its endpoints. Hall's theorem, with two slots at each vertex and one object per edge, gives an assignment with capacity two.

For the converse, label the assigned incidence positive, and for each \(a_e\) with coordinates \(a_i\) use \(P_e=\sum_{i\le j}a_i a_j y_{ij}\), \(Y_e^+=0\), \(Y_e^-=t_e\). Then \(\Psi(a,Y)=0\), the tangent and its exchange are complementary, \(p_e=0\), and the gradient ideal contains every within-edge quadratic. Every positive triple at a vertex repeats an assigned edge if repetitions are allowed, and no triple of distinct positive incidences occurs. All other triples have a zero factor. This proves sharpness when one is free to choose the incidence labels.

Apply this to the graph of \S{}2. The mixed products have witnesses by \S{}5, the value vanishes after correction, and the tangent determinant stays invertible. The assignment proves Theorem B. \(\square\)

\section{The return law and proof of Theorem A}

Take the \(M\) Hopf letters of \S{}1 and the set \(T\) of projected sheet changes from a proper continuous disk. Use \(A=2\) throughout by Theorem B.

For every \(p_1,\dots,p_M\in[0,1]\) one has
\[
 \boxed{\ \sum_i p_i \ \le\ A+\frac12
       \sum_{w\in T}\prod_{q_i^{\pm1}\text{ occurring in }w} p_i\ }.       \tag{*}
\]
The product counts occurrences with multiplicity.

\textbf{Proof.} Choose \(R\ge2\) bounding all word lengths in \(T\). A finite
cover of the Hopf rose of girth greater than \(R\) is obtained by extending
the partial right translations of the positive generators on the radius
\(R\) ball of the free group to permutations. In the finite permutation
group generated by them, every nonempty reduced word of length at most
\(R\) moves the empty word. Use that group's Cayley graph.

Independently retain each geometric edge of positive label \(q_i\) with
probability \(p_i\). From every vertex each \(w\in T\) specifies a unique
path in the original cover. It is simple by girth and survives with
probability the corresponding product in (*). Delete one edge per surviving
forbidden path up to reversal. As \(T\) is inverse closed, the expected
number of such paths is half the sum of the products times the vertex count.
No new reduced paths are created by deletion. The remaining graph has at
most \(A|V|\) edges by applying the geometric input to every component.
Its expected edge count is at least \(|V|\) times the left side of (*)
minus the expected number of deleted paths, proving (*).

\textbf{Direct norm test.} Suppose \(q_i\mapsto s_i\) is a marking trivial on the
ordinary letters and all \(w\in T\) evaluate to the identity. For every
probability vector \(r_i\) let
\(\mu=\frac12\sum_i r_i(\delta_{s_i}+\delta_{s_i^{-1}})\).
Then the norm \(\lambda\) of its convolution operator on \(\ell^2(\Gamma)\) satisfies
\[
                  \lambda>(1+\sqrt{2A})^{-2}.
\]
Indeed put \(\alpha=A+\sqrt{A/2}\). If the bound fails,
\(p_i=\alpha r_i\le2\alpha\lambda<1\), since each atom is bounded by the
operator norm. The words of length \(\ell\) contribute at most
\((2\alpha)^\ell\mu^{*\ell}(1)\le(2\alpha\lambda)^\ell\) to the sum in (*),
by including all unreduced identity words as well. Since \(T\) is finite,
\[
 \alpha < A+\frac12\sum_{\ell\ge1}(2\alpha\lambda)^\ell
        = A+\frac{\alpha\lambda}{1-2\alpha\lambda}\le\alpha.
\]
This is impossible. In particular \(A=2\) gives \(\lambda>1/9\).

\subsection*{Recovering a Følner set from one disk}

For \(M>6\), assume the \(M\) labels have symmetric empirical law \(\mu\). Set \(T_\ell=\{w\in T:|w|=\ell\}\). Specialize (*) to \(p_i=3/M\). Counting all signed strings returning to the identity gives
\[
 2\le\sum_{\ell\ge1}|T_\ell|(3/M)^\ell,\qquad
 |T_\ell|(3/M)^\ell\le6^\ell\mu^{*\ell}(1).
\]
At least one summand exceeds \(2^{-\ell}\), since those thresholds sum to one. Thus for the \textbf{same} length
\[
 \mu^{*\ell}(1)>12^{-\ell},\qquad |T_\ell|>(M/6)^\ell. \tag{4}
\]

Let \(S\) be a symmetric finite multiset with at least half its mass at the
identity, cardinality \(s\ge2\), and \(P\) its averaging operator on the
subgroup it generates. Write \(p_m=\langle\delta_1,P^m\delta_1\rangle\).
Take even \(k\) with \(M=s^k>6\). Mark the letters by the list of
all \(k\)-step words in \(S\), with multiplicity. Thus
\(\mu^{*\ell}(1)=p_{k\ell}\). For \(m=k\ell\) from (4), set
\(f=P^{m/2}\delta_1\). It has mass \(1\) and
\(\|f\|_2^2=p_m=p>12^{-\ell}\). Because \(0\le P\le I\), Jensen for the
spectral probability measure of \(\delta_1\) gives
\[
 \langle f,Pf\rangle=p_{m+1}\ \ge\ p^{1+1/m}>p\,12^{-1/k}.
\]
Thus \(\langle f,(I-P)f\rangle < p\log(12)/k\).
Set \(g=(f-p/4)_+\). Truncation is 1-Lipschitz so the Dirichlet energy
does not increase. Since \(f^2-g^2\le pf/2\) pointwise,
\(\|g\|_2^2\ge p/2\), while \(|\operatorname{supp}g|\le4/p\).

For a finite nonempty set \(A\) write
\(h_S(A)=\sum_{a\in S}|Aa\setminus A|/(s|A|)\).
Integrate the cardinalities of the level sets \(A_t=\{g^2>t\}\)
and their escaping edges. The integrals are \(\|g\|_2^2\) and
\[
 \int_0^\infty |A_t|h_S(A_t)\,dt
 =\frac{1}{2s}\sum_{x,a}|g(x)^2-g(xa)^2|
 \le\sqrt{2\langle g,(I-P)g\rangle}\,\|g\|_2,
\]
using zero integrand for the empty set and Cauchy--Schwarz.
Some nonempty \(A_t\subseteq B_S(k\ell/2)\) therefore satisfies
\[
 h_S(A_t)<2\sqrt{\log(12)/k},\qquad |A_t|<4\cdot12^\ell.
\]
If \(F_S(\epsilon)\) is the least size of such an \(A\) with
\(h_S(A)<\epsilon\), with infinity for no witness, (4) yields for a generic proper disk with \(N\) double points
\[
 N>\tfrac12\left(F_S(2\sqrt{\log(12)/k})/4\right)^{\log(s^k/6)/\log(12)}.
\]
The existence of the disks for every such \(k\) and every \(S\) already
implies amenability, since the individual escaping fractions are bounded
by \(s h_S(A)\) and \(S\) can include any prescribed finite subset.

In particular, if the finite-set Følner condition fails, choose \(S\) containing a witnessing set, add inverses and sufficiently many identities, and then fix \(k\) large enough that the displayed escape bound is impossible. The grope and marking were fixed by \(S,k\) before any disk was considered. This proves Theorem A. \(\square\)

\section*{Acknowledgments}
This work develops constructions from \cite[Sections~2--6]{O}, including the ribbon
operation, conjugated relations, wall potentials, algebraic approximation, and the
Frobenius quotient. The present proof uses simultaneous lifts and a vertexwise bound
to pass to finite labelled graphs after the disk has been chosen.

\end{document}